\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{enumitem,booktabs,tikz}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163F60}
\definecolor{accent}{HTML}{9F471E}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Homeomorphism of Polish spaces is a complete Sigma-1-2 equivalence relation},pdfauthor={Xuyang Peng}}
\setlist{leftmargin=*,topsep=5pt,itemsep=3pt}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Ca}{2^{\N}}
\newcommand{\Sii}{\boldsymbol{\Sigma}^{1}_{2}}
\newcommand{\PiI}{\boldsymbol{\Pi}^{1}_{1}}

\newcommand{\Eff}{\mathcal F}
\newcommand{\A}{\mathcal A}

\newcommand{\id}{\mathrm{id}}

\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Homeo}{\operatorname{Homeo}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\res}[2]{#1{\upharpoonright}#2}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ee}{\mathbf e}

\newcommand{\ol}{\overline}

\newcommand{\typ}{\mathcal L}
\newcommand{\row}[1]{\mathsf{#1}}
\newcommand{\tags}{\{\row E,\row R,\row F,\row T,\row I,\row B\}}
\newcommand{\eps}{\varepsilon}
\title{Homeomorphism of Polish spaces is a complete\\
\texorpdfstring{$\Sii$}{Sigma-1-2} equivalence relation}
\author{Xuyang Peng}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that homeomorphism of Polish spaces is complete for
$\Sii$ equivalence relations under Borel reducibility, answering a
question of Ferenczi, Louveau and Rosendal. A single one-dimensional,
contractible, uniquely arcwise connected Polish space suffices as the ambient space,
and the codes can be taken from a Cantor family of its contractible
retracts. More generally, one Borel map simultaneously realizes any
$\Sii$ equivalence relation and five $\Sii$ quasi-orders as
the existence of a homeomorphism, an embedding onto a retract,
a closed embedding, an embedding, a continuous injection and a
continuous bijection, subject only to the inclusions between
these relations. The proof
represents witnesses by integral flows on finite prefix sets. Continuity
forces bounded total variation and checks a coanalytic condition on
each surviving edge. As an application, topological conjugacy on a
compact Boolean group of isometries of a fixed Polish space is a
complete $\Sii$ equivalence relation.
\end{abstract}

\section{Introduction}

A homeomorphism between two Polish spaces is determined by what it
does on a countable dense set. The difficulty is to decide which
assignments on that set extend. For example, if the images are dense,
it suffices to check that a sequence of points of the dense set is
Cauchy exactly when its image is Cauchy, using compatible complete
metrics. The assignment is coded by one real, and the test ranges over
all reals. How much of this quantifier complexity survives when one
passes from individual maps to the classification of spaces?

Write $\Eff(U)$ for the Effros Borel space of closed subsets of a Polish
space $U$. Ferenczi, Louveau and Rosendal \cite[Question~17]{FLR}
asked whether homeomorphism on $\Eff(\R^{\N})$ is a complete $\Sii$
equivalence relation. They proved a lower bound for all analytic
equivalence relations, even with Lipschitz isomorphism in the positive
case \cite[Theorem~22]{FLR}. We obtain the full projective bound.

\begin{main}\label{main:homeo}
Homeomorphism on $\Eff(\R^\N)$ is a complete $\Sii$ equivalence
relation under Borel reducibility. There is a fixed one-dimensional,
contractible, uniquely arcwise connected Polish space $Z$ for which
this holds already on a Cantor family of closed contractible retracts
of $Z$.
\end{main}

Here completeness means that the relation belongs to $\Sii$ and
for every $\Sii$ equivalence relation $E$ on a standard Borel space $X$
there is a Borel map $x\mapsto Y_x$ with
\[
 x\,E\,y\quad\Longleftrightarrow\quad Y_x\text{ is homeomorphic to }Y_y.
\]
Thus the topology assigned to $x$ is independent of the object against
which it will be compared. This is stronger than completeness of the
set of pairs of homeomorphic spaces. One can even arrange that any
two spaces in the range of the reduction embed in one another as retracts
and admit continuous bijections in both directions.

\subsection{Simultaneous realization}

We use six relations on spaces, denoted by the letters in
Table~\ref{tab:maps}. All maps in the table are continuous.
An embedding is a homeomorphism onto its image with the subspace
topology. Having a continuous left inverse is equivalent to embedding
onto a retract. The image is then closed because it is the fixed set
of a continuous self-map of a Hausdorff space.

\begin{table}[ht]
\centering
\caption{Relations on spaces, with maps directed from $A$ to $B$.}
\label{tab:maps}
\begin{tabular}{@{}cl@{}}
\toprule
Relation & Required map $A\longrightarrow B$\\
\midrule
$\row E$ & homeomorphism\\
$\row R$ & embedding onto a retract\\
$\row F$ & embedding with closed image\\
$\row T$ & topological embedding\\
$\row I$ & continuous injection\\
$\row B$ & continuous bijection\\
\bottomrule
\end{tabular}
\end{table}

Let $\typ=\tags$. We say that a family $(Q_a)_{a\in\typ}$ on a common
set is a \emph{diagram} if $Q_{\row E}$ is an equivalence relation,
the other five relations are quasi-orders (reflexive and transitive),
and
\begin{equation}\label{eq:inclusions}
 Q_{\row E}\subseteq Q_{\row R}\subseteq Q_{\row F}
 \subseteq Q_{\row T}\subseteq Q_{\row I},
 \qquad Q_{\row E}\subseteq Q_{\row B}\subseteq Q_{\row I}.
\end{equation}
For instance a space may admit both an embedding and a continuous
bijection into another space, witnessed by different maps.
There is no further restriction on the six relations at this level
of generality.

\begin{main}\label{main:diagram}
There exist a bounded closed set $Z\subset\ell^2$ and a Cantor family
of closed subsets $S_u\subseteq Z$ with the following property.
For every diagram of $\Sii$ relations on a standard Borel space $X$,
there is a Borel injection $x\mapsto u(x)$ into the parameter space
such that for every $a\in\typ$,
\begin{equation}\label{eq:realization}
 x\,Q_a\,y\quad\Longleftrightarrow\quad
 S_{u(x)}\ \text{and}\ S_{u(y)}\ \text{are related by row }a
 \text{ in Table~\ref{tab:maps}, in that order}.
\end{equation}
The parameter space is $2^\N\times 2^\N$. The sets $S_u$ are images
of $Z$ under coordinate projections
preserving $Z$. They vary continuously in Hausdorff distance.
The injection $u$ can be continuous if $X$ is zero-dimensional Polish.

The following choices are possible for $Z$ and all $S_u$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{item:one} They are one-dimensional and uniquely arcwise
connected. Deleting one point leaves components whose closures are
finite trees with at most one branch point each.
\item\label{item:two} They are two-dimensional and contractible.
\item\label{item:simple} For diagrams with $Q_{\row R}=Q_{\row F}$,
they satisfy \textup{\ref{item:one}} and are contractible.
\end{enumerate}
\end{main}

In particular, each of the five quasi-orders is complete for $\Sii$
quasi-orders and each associated mutual relation is complete for
$\Sii$ equivalence relations. These conclusions hold even in
case~\ref{item:simple}, by taking every quasi-order equal to the
one to be represented and taking equality for $Q_{\row E}$.
Taking all five quasi-orders to be the full relation gives the
last assertion following Theorem~\ref{main:homeo}.

Carroy and Pequignot \cite[Question~8.20]{CP} ask about the complexity
of embeddability on closed subsets of an ambient Polish space
containing Cantor space but no square. Case~\ref{item:simple} realizes
the largest possible degree for this question. Our $Z$ contains a
closed copy of Baire space and contains no circle. For
Cantor space itself embeddability on closed subsets is a well-quasi-order
by the classification of countable compact metric spaces and the
perfect set theorem. The same construction gives a result on continuous
reducibility of functions on one fixed domain in
Section~\ref{sec:applications}.

\subsection{Conjugacy}

Each of our projections is the average of the identity and an
isometry flipping the signs of some coordinates. This gives a
classification problem in which even the underlying metric space
is fixed.

\begin{main}\label{main:conjugacy}
There is a one-dimensional contractible uniquely arcwise connected
Polish metric space $Z$ with a compact subgroup of $\Isom(Z)$
isomorphic to $(\Z/2\Z)^\N$ on which conjugacy by $\Homeo(Z)$ is
a complete $\Sii$ equivalence relation. This holds even on a Cantor
set of elements of order two. A single conjugacy class meets this
Cantor set in a complete $\Sii$ set.
\end{main}

Conjugators range over all homeomorphisms of $Z$. In fact the full
diagram in Theorem~\ref{main:diagram} can be realized by maps on $Z$
intertwining two isometries. The noncompactness of $Z$ matters here.
On compact metrizable spaces, coding the dynamics by its closed graph
puts topological conjugacy within the Polish group orbit bound by
Rosendal and Zielinski \cite[Section~2]{RZ}. Dai, Deng, Shi, Wu and
Yang \cite{Dai} obtain that orbit degree even for minimal compact
systems.

\subsection{Related work and proof strategy}

Compactness changes both problems. Zielinski \cite[Theorem~1]{Zielinski}
proved that homeomorphism of compact metric spaces is Borel
bireducible with a universal orbit equivalence relation of Polish
group actions. Chang and Gao \cite{CG} obtained the same degree for
continua, using fans to produce path-connected codes. Our radial
intervals have a similar role, with a noncompact space of labels.
For compact sources, continuous injections into
Hausdorff targets are closed embeddings. Louveau and Rosendal
\cite[Theorem~4.5]{LR} proved complete analytic complexity of
embeddability for compact plane sets, and Marcone and Rosendal
\cite{MR} obtained it for finitely branching dendrites.
The proof of Friedman and Motto Ros \cite[Corollary~3.14]{FMR}
already gives a simultaneous realization. Their Borel map to compact
plane sets realizes any analytic quasi-order by embeddability and
equality of inputs by homeomorphism. We allow an arbitrary $\Sii$
equivalence relation in place of equality, raise the quasi-order
to the same pointclass and separate the five kinds of maps.
Camerlo, Marcone
and Motto Ros \cite[Theorem~5.15]{CMR} obtained invariant
universality for embeddings of dendrites, allowing a Borel
restriction closed under homeomorphism. Here we prescribe the
relations on the image of a single injection. Invariant saturation
is a different requirement.

The problem of realizing the complexity of two relations simultaneously
also occurs for isomorphism and embeddability of countable structures.
Motto Ros \cite[Theorems~3.3 and~3.4]{Motto} treated pairs consisting
of a relation Borel bireducible with isomorphism and an analytic
quasi-order under hypotheses on their degrees. In our setting the
input relations are on one set, and we prescribe their values on
each pair of inputs.

Our first step is to represent a witness by a directed edge in a
coanalytic set of edges. We want a map of spaces to give a path of
such edges. A choice of an integral flow at every finite level of a
prefix tree is countable data. Two obstacles remain. A coherent
flow can keep splitting forever, and the branches it follows might
encode invalid witnesses. We arrange that continuity at one set
of limit points bounds the total variation, forcing a finite sum
of branches. Continuity at a second set rules out every branch
with an invalid witness.

The flow acts by translations on countably many sets of isolated
points. We distinguish the rows of the diagram by changing which
sequences of points converge under translations. The remaining
task is to force an arbitrary continuous injection to act as one
of these translations. Our construction uses the ideas of marking
points by attached stars in \cite[Section~8]{FLR} and of having
disjoint pieces approach prescribed intervals in
\cite[Section~4.2]{LR}. A single tree with seven arms, repeated
at decreasing distances from the marked intervals, encodes an
ordered triple even under a continuous injection. A separate
pair of short arms detects the existence of a continuous left inverse.
Sections~\ref{sec:flows}--\ref{sec:forks} carry out this construction.
Section~\ref{sec:books} gives a contractible realization of the full
diagram by recognizing the original space inside a two-dimensional
one.

\section{Parameters and upper bounds}\label{sec:upper}

We use boldface pointclasses. A quasi-order $Q$ is Borel reducible to
$Q'$ if some Borel map $f$ satisfies $x\,Q\,y\iff f(x)\,Q'\,f(y)$.
Completeness for a pointclass of quasi-orders means membership and
reducibility to the given relation of every quasi-order in that
pointclass on a standard Borel space. We use the analogous convention
for equivalence relations. Completeness of a \emph{set} will refer to
continuous reductions from zero-dimensional Polish spaces.

We write $\N=\{0,1,\ldots\}$ and $C=\Ca$. All dimensions are covering
dimensions. We use the countable closed sum theorem and the product
inequality for separable metrizable spaces \cite{Engelking}.
We recall some details of the descriptive set theoretic coding
to make clear where each real quantifier occurs. We use the standard
Borel isomorphism, projection and Lusin--Souslin theorems as in
\cite{Kechris}. For the classical upper bound for homeomorphism
see also \cite[Section~14.4]{Gao}.

\begin{prop}\label{prop:upper}
On $\Eff(U)$ for any Polish $U$, each relation in
Table~\ref{tab:maps} is $\Sii$.
\end{prop}
\begin{proof}
The Effros structure is generated by the tests of meeting an open
set. Membership of a point in a closed set is Borel by a countable
base. We can guess a Borel map on a closed set $A$ by coding its
output bits after a fixed Borel isomorphism of $U$ with a Borel
subset of $C$. For each bit use a Borel code on $U$ and restrict it
to $A$. Well-foundedness of the countably many codes is coanalytic.
For well-founded codes, evaluation at a point is witnessed by a
consistent assignment of truth values to the nodes of each code
tree. Such assignments exist and are unique by induction, and their
consistency is Borel.

Thus an incorrect output range, failure of injectivity or failure of
a composition identity is witnessed by points and assignments.
Discontinuity has a witness of the same kind using a convergent
sequence and its limit. For an embedding $f:A\to B$ also require
\[
 f(x_i)\longrightarrow f(x)\quad\Longrightarrow\quad x_i\longrightarrow x.
\]
For a closed embedding require convergence of $(x_i)$ in $A$ whenever
$(f(x_i))$ converges in $B$. Convergence of a sequence is a Borel test, since it is
equivalent to being Cauchy in a fixed complete metric on $U$ for
sequences in a closed subspace. The requirement is necessary and,
for a continuous injection, suffices for closedness and inverse
continuity. For
$\row R$ guess a continuous left inverse. For $\row B$ guess a
Borel two-sided inverse, available by Lusin--Souslin, and for
$\row E$ require it to be continuous. Ill-founded codes and codes
admitting any of the failure witnesses just described form an
analytic set. Projecting its complement gives the claimed bound.
\end{proof}

\paragraph{A fixed parameter space.}
Set $V=C\times C$. We use one fixed coanalytic set
$P_a\subset V\times V\times C$ for each $a\in\typ$. Write
\[
 ((p,x),(q,y),w)\in P_a
 \quad\Longleftrightarrow\quad p=q\ \text{ and }\ (p,x,y,w)\in U_a,
\]
where the sections of the six $U_a$ at the same $p\in C$ range
jointly over all six-tuples of coanalytic subsets of $C^3$.
Indeed, each complement is a projection of a closed subset of
$C^3\times\N^\N$. Code its tree by membership bits, using disjoint
sets of bits for the six trees. The condition that all the prefixes
of a proposed branch have bit one is closed jointly in the code and
the branch. Fix closed sets
\begin{equation}\label{eq:bad}
 D_a\subset (V^2\times C)\times\N^\N,\qquad
 \operatorname{proj}_{V^2\times C}D_a=(V^2\times C)\setminus P_a .
\end{equation}

Identify a given $X$ with a Borel subset of $C$, extending each
relation by equality off this subset. For zero-dimensional Polish $X$
use the embedding given by membership in a countable clopen base.
Choose $p$ so that
\begin{equation}\label{eq:predicate}
 x\,Q_a\,y\quad\Longleftrightarrow\quad
 \exists w\in C\ \ ((p,x),(p,y),w)\in P_a .
\end{equation}
This is possible since a Baire space witness can be recoded in a Borel
subset of $C$. The output parameter is $u=(p,x)$. We construct all
$S_u$, $u\in V$, uniformly, without testing whether the predicates at
$p$ give a diagram. We use the diagram laws only when deducing
relations from a finite path at a chosen $p$.

\section{Finite flows from coherent translations}\label{sec:flows}

A letter $\ell=(u,v,w)\in L=V^2\times C$ of type $a$ describes an
edge from $u$ to $v$. It is \emph{accepted} if $\ell\in P_a$.
The roles of signs in our construction are as follows. Reversing an
$\row E$-edge is harmless. Most other types will act by translations
of nonnegative integers, so that a positive coefficient prevents
surjectivity. For $\row B$ we need a directed edge acting by a
bijection. We allow translations of all of $\Z$ and use continuity to
force the translating integer to be nonnegative.

For $n\ge1$ let $V_n,L_n$ denote the sets of simultaneous length-$n$
prefixes of the Cantor coordinates of $V,L$, respectively. Define
\[
 M_{\row E}=M_{\row B}=\Z,\qquad
 M_{\row R}=M_{\row F}=M_{\row T}=M_{\row I}=\N,\qquad
 A_n=\prod_{a\in\typ} M_a^{L_n}.
\]
Write $\pi_n:A_{n+1}\to A_n$ for summation over one-step extensions
in each type. The additive map $\partial_n:A_n\to\Z^{V_n}$ sends
a unit vector at $(s,t,r)$ of any type to $\ee_t-\ee_s$.
The norm $\norm{d}_1$ sums absolute values over all types and prefixes.

For $u=(p,x)$ and $v=(p,y)$ consider sequences $g_n\in A_n$ with
\begin{equation}\label{eq:coh}
 \pi_n g_{n+1}=g_n,\qquad
 \partial_n g_n=\ee_{\res{v}{n}}-\ee_{\res{u}{n}}.
\end{equation}
Call such a sequence \emph{admissible} if in addition
\begin{align}
 &\sup_n\norm{g_n}_1<\infty,\label{eq:var}\\
 &g_n^a(\res{\ell}{n})=0\text{ for all sufficiently large }n
       \quad\text{for every }a\in\typ,\ (\ell,z)\in D_a,\label{eq:cert}\\
 &g_n^{\row B}(s)\ge0\quad\text{for every }n,\ s\in L_n.\label{eq:positive}
\end{align}
The eventual bound in \eqref{eq:cert} can depend on the branch.

\begin{lem}\label{lem:stable}
An admissible sequence is the sequence of prefixes of a finite integral
sum of distinct accepted typed letters with nonzero coefficients,
positive except possibly in type $\row E$, and boundary $\ee_v-\ee_u$.
Conversely every such sum, including the empty sum when $u=v$, gives
an admissible sequence.
\end{lem}
\begin{proof}
The integer norms are nondecreasing by coherence. Once they stabilize,
every triangle inequality at every parent is an equality. In particular
a zero coordinate then has only zero children. From this stage the
number of nonzero coordinates is nondecreasing and bounded by the
constant norm. Once this number also stabilizes, each nonzero parent
has just one nonzero child with the same coefficient. Following the
children and projecting back to earlier levels gives
\[
 g_n=\sum_{i=1}^m c_i\ee_{a_i,\res{\ell_i}{n}}
\]
at every level. The signs follow from the monoids and
\eqref{eq:positive}. If $\ell_i\notin P_{a_i}$, take a witness
in \eqref{eq:bad}. At all levels separating the distinct typed
letters the corresponding coordinate is $c_i\ne0$, contradicting
\eqref{eq:cert}. Separating all distinct endpoints and $u,v$ at
one level gives the claimed boundary in the free abelian group on $V$.
Conversely, the sum of the absolute coefficients bounds the prefix
norms. A rejected letter eventually separates from every supported
letter of its type, which gives \eqref{eq:cert}. The other conditions
follow by projection.
\end{proof}

\begin{lem}\label{lem:path}
For $p$ as in \eqref{eq:predicate}, $x\,Q_a\,y$ holds if and only if
there is an admissible sequence from $u$ to $v$ using only the types
in the corresponding column below.
\[
\begin{array}{c|cccccc}
 a&\row E&\row R&\row F&\row T&\row I&\row B\\ \hline
 \text{types}&\row E&\row E,\row R&\row E,\row R,\row F&
 \row E,\row R,\row F,\row T&\text{all}&\row E,\row B
\end{array}
\]
\end{lem}
\begin{proof}
A witness to $x\,Q_a\,y$ gives a single letter of type $a$ with
coefficient one. Conversely, take the finite sum in
Lemma~\ref{lem:stable}. Reverse its negatively weighted $\row E$-edges
and give them positive weights. If $u\ne v$ and $v$ is not reachable
from $u$, summing the boundary over the reachable vertices gives $-1$.
But no edge leaves that set, so the sum is nonnegative. Thus there is
a path. Every edge on it stays at parameter $p$. By symmetry of
$Q_{\row E}$ and \eqref{eq:inclusions} each step belongs to $Q_a$.
Use transitivity, or reflexivity if $u=v$.
\end{proof}

Notice the order of the two stabilizations in Lemma~\ref{lem:stable}.
Counting the support before excluding cancellation would allow new
nonzero children at a zero parent. We next force the needed bound
without specifying how large it may be.

\section{Continuity tests on a countable set of markers}\label{sec:tests}

We construct a fixed complete ultrametric space $K$ of diameter one
with a countable dense set $M$ of isolated points, called markers.
On $M$ we put unary colors and colored directed arrows. The only
dependence on $u$ will be in some unary colors. We want an injection
respecting these data to have the form prescribed by
\eqref{eq:coh}, and its extension to $K$ to detect the additional
conditions. All disjoint sums below put distinct summands at distance
one.

\subsection{Forcing translations}

First include the discrete core of markers $[n,d]$, $d\in A_n$,
with color
\[
       (\mathrm{core},n,\partial_n d-\ee_{\res{u}{n}}).
\]
For each $n$ and nonzero $b\in A_n$ use a separate arrow color
for all $[n,d]\to[n,d+b]$. Include also the projection arrows
$[n+1,d]\to[n,\pi_n d]$ with one more color per level.

The other markers are in countably many disjoint test fibers. For
each fiber $Q$, specify an onto additive map $f:A_n\to Q$,
identifying $Q$ with its coordinate monoid. Give the markers in
$Q$ one fresh color, and use a fresh arrow color for the arrows
$[n,d]\to f(d)$. All arrow endpoints are distinct from their sources.

\begin{lem}\label{lem:translation}
An injection of markers preserving colors and arrows from the data
for $u$ to those for $v$ acts on each core level by $d\mapsto d+g_n$
for a sequence satisfying \eqref{eq:coh}, and on each test fiber by
$j\mapsto j+f(g_n)$. Conversely, these formulas give an injection
preserving and reflecting all colors and arrows.
\end{lem}
\begin{proof}
Write $[n,g_n]$ for the image of $[n,0]$. The difference arrows out
of this zero determine every other image on the level. Projection
arrows at zero give coherence and core colors give the boundary.
The test arrows determine the whole fiber by surjectivity. Conversely
all translations are injective by cancellation. Additivity gives
preservation. For reflection, for example, $j+f(g_n)=f(d+g_n)$
implies $j=f(d)$. The same cancellation works for the other arrows
and for the equality of colors between source and target.
\end{proof}

\subsection{Two tests with a space of ends}

We give a common metric description. Let $T$ be a closed set of
infinite strings over a countable discrete alphabet. At each nonempty
finite prefix $s$ occurring in $T$ put a fiber of markers $(s,d)$
with heights $h(s,d)\in[2^{-|s|},1]$, the lower bound attained.
Include each $t\in T$ as an \emph{end} with height zero. Use the
strings as bases, padding finite ones forever with a fresh symbol.
For distinct points set
\[
 d_K(b,b')=\max\{\rho(\operatorname{base}(b),\operatorname{base}(b')),
                         h(b),h(b')\},
\]
where $\rho$ gives distance $2^{-j}$ at the first difference $j$,
starting at zero. The diagonal has distance zero. This is an
ultrametric. A sequence converges to an end precisely when its bases
converge to that branch and its heights tend to zero. A Cauchy
sequence without a constant tail must have heights tending to zero,
so its bases converge to an infinite branch, which is in $T$ by
closedness. The minimizing markers witness density. For empty $T$
this construction contributes nothing.

\paragraph{Variation.}
Take all strictly increasing sequences of positive integers, a closed
set. At $s=(n_1,\ldots,n_k)$ use $A_{n_k}$ with the identity test
map and
\[
 h(s,d)=\max\{2^{-k},\min(1,\norm d_1/k)\}.
\]
The test has depth $k$ but inspects the arbitrarily distant level
$n_k$.

\paragraph{Certificates.}
For each type $a$ use the closed branch set $D_a$, taking the tuple
of coordinates at each position as one symbol. At a prefix $(s,r)$
of length $k$ with $s\in L_k$ and $r\in\N^k$ use the fiber $M_a$
with test map $d\mapsto d^a(s)$ on $A_k$. Its heights are $2^{-k}$
at zero and one elsewhere.

\begin{lem}\label{lem:ends}
Continuity of an extension on these pieces forces
\eqref{eq:var} and \eqref{eq:cert}. Under these two conditions,
fixing all their ends gives a closed embedding on the pieces.
\end{lem}
\begin{proof}
If the norms are unbounded choose strictly increasing $n_k$ with
$\norm{g_{n_k}}_1\ge k$. The zero markers along this branch converge
to its end. Their images are pairwise at distance one. If
\eqref{eq:cert} fails, use the zero markers along the offending
branch at the levels with a nonzero coefficient.

Conversely, the change in a variation height is bounded by
$\sup_n\norm{g_n}_1/k$. At a certificate end $(\ell,z)\in D_a$,
the finite support argument of Lemma~\ref{lem:stable} applies without
the sign condition \eqref{eq:positive}. The letter $\ell$ differs
from all supported letters of type $a$. Some prefix of $\ell$
therefore has no supported extension of that type. All translations
on the corresponding subtree vanish. This controls sequences
approaching the end through other branches as well. In either test,
markers tend to an end exactly when their images do, and all ends
are included in the image. This also proves closedness since markers
are isolated.
\end{proof}

\subsection{Four tests distinguishing the rows}

For $a\in\{\row I,\row T,\row F\}$ put
$m_a=\sum_{s\in L_1}g_1^a(s)$. Coherence makes this mass independent
of the level, and it vanishes exactly when the type is absent.
A \emph{mass test} for $a$ uses the onto map
$d\mapsto\sum_{s\in L_1}d^a(s)$ on $A_1$. Thus its coordinate $j$
is translated by $m_a$.

In a block with one end, heights give distances to the end and the
maximum of the two heights gives the distance between distinct
markers. As before this gives a complete ultrametric. In the following
list each $k\ge1$ specifies a separate test fiber, also indexed by
the block or bit indicated. The variable $j$ runs within that fiber.

\paragraph{Type $\row B$ forces a direction on bijections.}
For each $n\ge1$, $s\in L_n$, take a block of fibers $\Z$ with map
$d\mapsto d^{\row B}(s)$. Give $(k,j)$ height $2^{-k}$ for $j\ge0$
and one for $j<0$, with one end for the block. A negative translation
sends the convergent sequence $(k,0)$ to a separated sequence.
This forces \eqref{eq:positive}. Every nonnegative translation is a
continuous bijection fixing the end. For a positive shift, the
sequence $(k,-1)$ has images converging to the end although it does
not itself converge. This excludes embeddings.

\paragraph{Type $\row I$ allows failure of inverse continuity.}
Use the mass test on $\N$ with one end. The height of $(k,j)$ is
$2^{-k}$ for $j\ge1$ and one for $j=0$. The shift by $m_{\row I}$
is continuous and fixes the end. If positive it fails to be an
embedding, by the sequence $(k,0)$.

\paragraph{Type $\row T$ allows a missing limit.}
Use the mass test on $\N$. Now the sets with constant $j$ are
separate rows at mutual distance one. Row zero is discrete with
pairwise distances one. Each row $j\ge1$ is a convergent sequence
$(k,j)$ with heights $2^{-k}$ over its own end $p_j$. A shift by
$m_{\row T}$ sends $p_j$ to $p_{j+m_{\row T}}$. This is an embedding,
since the markers of a convergent sequence form a discrete subspace.
For $m_{\row T}>0$, row zero acquires a limit $p_{m_{\row T}}$
outside the image.

\paragraph{Type $\row F$ prepares the test for a left inverse.}
Take two copies of the mass test at each $k$, indexed by $b=0,1$.
There is now an end $q_j$ in \emph{every} row $j\ge0$. The markers
$a_{j,k,b}$ over it have height $2^{-k}$, with rows at distance one
as before. Shifting the row index by $m_{\row F}$ on both markers
and ends gives a closed embedding. We will attach extra trees near
the positive rows in Section~\ref{sec:forks}.

\begin{prop}\label{prop:K}
A marker injection as in Lemma~\ref{lem:translation} has a continuous
extension to $K$ if and only if its sequence is admissible. The
extension is unique and injective. It is
\begin{enumerate}[label=\textup{(\alph*)}]
\item an embedding exactly when types $\row B,\row I$ vanish,
\item a closed embedding exactly when types $\row B,\row I,\row T$ vanish,
\item a bijection exactly when types $\row R,\row F,\row T,\row I$ vanish.
\end{enumerate}
\end{prop}
\begin{proof}
Combine Lemma~\ref{lem:ends} and the block descriptions. All ends
are limits of markers, so the formulas for their images are forced.
For surjectivity, the zero of every core level needs a preimage.
This rules out every nonzero translation on an $\N$ coordinate.
Conversely, if these types vanish, the remaining translations are
bijections on the fibers and fix every end.
\end{proof}

The space $K$ is fixed before the choice of $p$. In particular the
description of a test fiber never calls for deciding whether a prefix
has an infinite extension in an input-dependent tree.
The variation ends form a closed copy of Baire space, by coding
successive positive gaps.

\section{An ordered triple from seven arms}\label{sec:trees}

We now replace the marked data by ordinary spaces. A continuous
injection can send a vertex of a tree to a vertex of higher degree
and need not preserve adjacency in a graph. We encode each relation
by a sequence of finite trees. Their branch points approach a common
root, while the ends of their arms converge to the entries of the
relation.

\subsection{One ternary relation}

Enlarge $M$ and $K$ by discrete markers $c_0,c_1,\ldots$ at distance
one from one another and the old space. Number all unary and arrow
colors by distinct positive integers. Define $\A_u\subseteq M^3$
by including
\begin{equation}\label{eq:ternary}
 (c_0,c_0,c_0),\qquad (c_i,c_i,c_{i+1})\quad(i\ge0),
 \qquad (a,c_0,c_d),\qquad (a,b,c_d).
\end{equation}
The last two forms range over old markers of unary color $d$ and
arrows of color $d$ from $a$ to $b$, respectively. All arrows are
loop-free. Any injection preserving triples fixes $c_0$ by the
constant triple. It then fixes the successive $c_i$ by the triples
whose first two entries agree and whose third entry is different.
The old markers must therefore go to old markers. The last two forms
give preservation of the original data. Conversely the translations
of Lemma~\ref{lem:translation}, extended by the identity on the
$c_i$, preserve and reflect triples.

\subsection{Hilbert coordinates}\label{sub:coordinates}

Round each positive distance of $K$ up to the least dyadic power
$2^{-j}$ greater than or equal to it. The resulting complete
ultrametric $\delta$ is between the original metric and twice that
metric, and the four tests in the last subsection of
Section~\ref{sec:tests} are unchanged. Write $B_n(a)$ for the closed
$\delta$-ball of radius $2^{-n}$ about $a$. There are only countably
many such balls by separability. With orthonormal coordinate vectors
indexed by the indicated pairs, let
\[
 \kappa(a)=\sum_{n\ge1}\sqrt{(4^{1-n}-4^{-n})/2}\,\ee_{n,B_n(a)} .
\]
At distance $2^{-j}$ the two lists of balls first differ at $j+1$
and differ thereafter. The squared norm of the difference telescopes
to $4^{-j}$. Thus $\kappa$ is an isometry into the unit ball of a
separable real Hilbert space $H$.

Use triples of coordinates in the Hilbert sum
$\R\oplus H\oplus H'$, with $H'$ a fresh separable Hilbert space.
Vectors for different names in $H'$ are orthonormal. For a ternary
relation $\A\subseteq M^3$, first form a space $S^0(\A)$ as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $a\in K$ take the radial interval
\[
       r_a(s)=(s,s\kappa(a),0),\qquad 0\le s\le1.
\]
Its initial point is the common root $o$. Identify $a$ with $r_a(1)$.
At each marker $a$ attach eight terminal segments, adding to its last
coordinate $t\eta_a\ee_{a,l}$ for $0\le t\le1$, $1\le l\le8$.
Here $0<\eta_a\le1$ tends to zero off finite sets.
\item Index potential pairs of trees by $i=(\tau,n)$ with
$\tau\in M^3$, $n\ge1$. Choose $0<\eps_i\le1$ tending to zero off
finite sets of these indices. For $\tau\in\A$ include both signs
$\xi=\pm1$. Take the stem from $o$ to the hub $(0,0,\xi\eps_i\ee_i)$.
From this hub take seven arms, parametrized by
\begin{equation}\label{eq:arm}
 \big(s,s\kappa(a_l),\xi\eps_i(\ee_i+s\ee_{i,l})\big),
 \qquad 0\le s\le1,\quad 1\le l\le7 .
\end{equation}
For $\tau=(a,b,c)$ the list of labels is $(a,b,b,c,c,c,c)$.
The opposite signs allow us to exchange the two copies by an isometry.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.74cm,thick,>=stealth,font=\small]
\coordinate (o) at (0,0);
\coordinate (h) at (1.15,0);
\draw[ink] (o)--(h);
\foreach \y in {3,2,1,0,-1,-2,-3}{
 \draw[ink] (h)--(4.05,\y);
 \fill[ink] (4.05,\y) circle (1.6pt);
}
\foreach \y/\z in {3/3,2/1.5,1/1.5,0/-1.5,-1/-1.5,-2/-1.5,-3/-1.5}{
 \draw[densely dotted,accent,->] (4.18,\y)--(6.15,\z);
}
\foreach \y/\name in {3/a,1.5/b,-1.5/c}{
 \fill[accent] (6.28,\y) circle (2pt) node[right=5pt,black] {$\name$};
}
\fill (o) circle (2pt) node[left] {$o$};
\fill (h) circle (2pt) node[above left] {$h_i$};
\node[align=left,anchor=west] at (7.6,.5)
  {tip limits\\[2pt]as $n\to\infty$};
\end{tikzpicture}
\caption{One tree for $(a,b,c)$. Dotted arrows indicate convergence
of tips, with no added paths. The hub $h_i$ tends to $o$.}
\label{fig:seven}
\end{figure}

For the full diagram we will also add a fixed family of auxiliary
trees, all of order at most three, specified in
Section~\ref{sec:forks}. Write $S(\A)$ for the space with the chosen
option, either with or without these trees. Put
\[
                Z=S(M^3),\qquad S_u=S(\A_u).
\]
We give the proofs for $S^0$ first and indicate explicitly the
properties needed from the auxiliary trees.

\begin{lem}\label{lem:geometry}
Each $S^0(\A)$ is bounded, closed in the Hilbert sum, one-dimensional
and uniquely arcwise connected. The closures of its components off
$o$ are the individual trees in \eqref{eq:arm} with their stems and
the individual radial intervals with their terminal segments.
Each such closure has a single initial direction at $o$.
The space $S^0(\A)$ is contractible.
\end{lem}
\begin{proof}
The union of radial intervals is closed. For a limit with positive
first coordinate divide the second coordinate by the first and use
completeness of $\kappa(K)$. If the first coordinate tends to zero
the points tend to $o$. Every attached tree or segment is compact,
and the distances to the radial part on distinct attachments tend
uniformly to zero. This proves closedness, and the bounds on the
coordinates give boundedness. The radial part is the union of $o$
and the closed products $[1/n,1]\times K$ in radial coordinates.
They have dimension one for $n>1$ since $K$ is zero-dimensional.
The countable closed sum theorem gives the dimension assertion.

Each signed tree with $o$ removed is open in the punctured space
by the sign of its $\ee_i$ coordinate, and closed there by compactness
of the whole tree. In the remaining radial and terminal part off $o$,
division of the second coordinate by the first, followed by
$\kappa^{-1}$, gives a continuous map to $K$. Its fibers are connected,
and $K$ is totally disconnected. This proves the component description.
An arc leaving $o$ stays in the closure of one component. Two points
of that component cannot be joined by an arc detouring through $o$,
since the parts adjacent to $o$ would overlap. Unique arcs now follow
from the finite trees, joining through $o$ for different components.

First shrink all terminal segments into their markers. Next decrease
$s$ to zero by a common factor on the radial intervals and the seven
arms, keeping the stems fixed. Finally shrink the stems to $o$.
These homotopies agree at all joints. For joint continuity across
distinct attachments, the terminal displacements are at most $\eta_a$
and the arms stay within $\sqrt2\eps_i$ of the corresponding radial
points throughout. The stems have lengths $\eps_i$. These bounds
also apply at the root.
\end{proof}

\subsection{Recovering triples under injections}

For a point $z$ count the largest number of arcs starting at $z$
and pairwise disjoint except at $z$, allowing an infinite value.
This count cannot decrease under a continuous injection, by
compactness of each arc. Lemma~\ref{lem:geometry} shows that the
count is infinite only at $o$, nine exactly at the markers, and
eight exactly at the hubs. Elsewhere it is at most two. The
arguments below also apply when there are additional components
off $o$ whose closures are finite trees with a single direction
at $o$ and at most three directions elsewhere.

\begin{prop}\label{prop:read}
Any continuous injection $h:S_u\to S_v$ fixes $o$, takes $K$ into
$K$ and induces on $M$ a triple-preserving injection. If $h$ is
surjective, it maps the markers onto the markers.
\end{prop}
\begin{proof}
The direction counts force the root and take markers to markers.
Their closure is the copy of $K$ at the radial endpoints.

Fix $\tau\in\A_u$ and consider its positive copies as $n\to\infty$.
The hubs tend to $o$. Their images have at least eight directions
and eventually cannot be markers since markers have first coordinate
one. Thus eventually they are hubs of distinct target trees.
By uniqueness of arcs the stem maps onto the stem. The seven arms
must use distinct remaining directions at the target hub, so they
use all seven arms. They may end partway along those arms.

For each $l$ the source tips converge to the marker $a_l$.
Their images converge to $h(a_l)$. In \eqref{eq:arm} this forces
the image parameters to tend to one and their labels to converge
in $K$ to $h(a_l)$. Since this marker is isolated in $K$, the label
is eventually exactly $h(a_l)$. For large $n$ all seven labels are
correct simultaneously. The number of occurrences of each marker
specifies its positions in the ordered triple by binary expansion
with weights $1,2,4$, even if some entries coincide. The target
triple is therefore $h(\tau)$.

Finally each component off $o$ maps into one such component.
Different components have different target components, since two
arcs starting at $o$ into the same component would overlap beyond
$o$. For a bijection, each component must then map onto its target.
On the compact closures the map is a homeomorphism, and the points
with nine directions correspond in both directions.
\end{proof}

\subsection{Extending translations}

Call the extension on $K$ given by Proposition~\ref{prop:K} $h_K$.
On radial intervals use $r_a(s)\mapsto r_{h_K(a)}(s)$, and on
terminal segments preserve the index and fractional position.
Map each signed tree for $(\tau,n)$ to that for $(h_K(\tau),n)$,
preserving the sign, arm indices and fractional positions on every
segment. This gives both a map $S^0(\A_u)\to S^0(\A_v)$ and a
self-map of $S^0(M^3)$, since the marker map preserves triples.
We refer to these as the canonical maps.

\begin{lem}\label{lem:extend}
The canonical maps are continuous injections. They preserve the
properties of being an embedding, a closed embedding, a bijection
and a homeomorphism whenever $h_K$ has the corresponding property.
\end{lem}
\begin{proof}
On each finite tree the map is a homeomorphism onto the chosen
target tree. On the radial part continuity follows from the formula,
including at $o$ by boundedness. For a sequence on distinct terminal
segments or distinct signed trees, compare it with its radial points,
using the root for the stems. The distances to those points tend to
zero both before and after mapping since the target attachments are
distinct. This proves continuity by passing to subsequences on a
fixed attachment or on distinct attachments.

For an embedding, reverse the argument for a sequence converging
to a point of the image. Every image point in the radial part comes
from the radial part. At a positive radial limit the labels converge
in $h_K(K)$, where the inverse is continuous, and at radius zero the
preimages tend to $o$. For a closed embedding, a limit along distinct
attachments at positive radius has its label in the closed set
$h_K(K)$. This gives closedness. If $h_K$ is bijective, the marker
permutation reflects triples by Lemma~\ref{lem:translation} and
\eqref{eq:ternary}, so every target tree occurs.
\end{proof}

\section{Closed copies and retracts}\label{sec:forks}

We complete the proof in dimension one. The distinction between a
closed copy and a retract is local in our example. We arrange one row
in which every sufficiently short path has a constant label. In each
later row arbitrarily short arcs can approximate two different labels.
A continuous left inverse would transfer these arcs back to the first
row.

\subsection{Auxiliary trees}

For the full diagram add the following trees to every $S^0(\A)$,
including the ambient one. Use the notation $q_j,a_{j,k,b}$ from
the $\row F$ test. For each $i=(j,k,l)$ with $j,k,l\ge1$ write
$d_k=2^{-k}$ and use fresh orthonormal vectors $v_i,v_{i,0},v_{i,1}$
in $H'$. Join $o$ by a straight stem to the fork
\[
        (1,\kappa(q_j),d_k v_i)
\]
and join the fork by two straight segments to
\begin{equation}\label{eq:tips}
 z_{j,k,l,b}=(1,\kappa(a_{j,k,b}), (d_k/l)v_{i,b}),\qquad b=0,1 .
\end{equation}
There are no such trees in row zero. With $j,k$ fixed and $l\to\infty$,
the tips tend to $a_{j,k,0}$ and $a_{j,k,1}$. The entire arc between
the tips lies within $\sqrt2\,d_k$ of $q_j$, uniformly in $l$,
by convexity of a Hilbert ball.

\begin{lem}\label{lem:aux}
The enlarged spaces are closed and have all the properties in
Lemma~\ref{lem:geometry} except for the assertion about contractibility,
with the new trees included among the component closures. The
canonical maps extend to these trees by replacing $j$ by $j+m_{\row F}$
and preserving all other indices and fractional positions.
Proposition~\ref{prop:read} and Lemma~\ref{lem:extend} hold for
the enlarged spaces.
\end{lem}
\begin{proof}
The new trees meet the old space and one another only at $o$.
Each is clopen off $o$ by its private coordinates and compactness.
For a convergent sequence visiting distinct new trees the last
coordinates tend to zero by orthogonality. On stems, a positive
limiting first coordinate forces $k\to\infty$ and $j$ eventually
constant, by the separation of the $q_j$. The limit is on the radial
interval of that $q_j$. At limiting radius zero the limit is $o$.

On arms with $k\to\infty$ the bound $\sqrt2\,d_k$ forces $j$
eventually constant, with limit $q_j$. If $k$ stays bounded, pass
to a fixed $k$ and side $b$. Vanishing of the $v_i$ coordinate
forces the fractional position to tend to the tip, and vanishing
of the $v_{i,b}$ coordinate forces $l\to\infty$. Row separation
then gives $j$ eventually constant and the limit is $a_{j,k,b}$.
These cases suffice by passage to subsequences.

This proves closedness. Countably many additional closed trees
preserve the dimension bound. Their component closures have the
properties used in Proposition~\ref{prop:read}. The same limit
descriptions hold in both directions for the shifted rows, and all
the limits just listed in the target of the shift belong to its
image. This proves the extension assertions. In the bijective case
$m_{\row F}=0$ by Proposition~\ref{prop:K}.
\end{proof}

\begin{lem}\label{lem:obstruction}
In the enlarged spaces let $h:S_u\to S_v$ be an embedding. If a
continuous left inverse is defined on even a neighborhood of $h(S_u)$
in $S_v$, then $m_{\row F}=0$ for its induced translation.
\end{lem}
\begin{proof}
Suppose $j=m_{\row F}>0$. Proposition~\ref{prop:read} and the
test arrows give $h(a_{0,k,b})=a_{j,k,b}$ and hence $h(q_0)=q_j$.
In $S_u$ take the open neighborhood $O$ of $q_0$ given by
\[
        s>1/2,\qquad \norm{y/s-\kappa(q_0)}<1/3
        \quad\text{in coordinates }(s,y,z).
\]
A new stem has $y/s=\kappa(q_{j'})$ for some $j'\ge1$, at distance
one from $\kappa(q_0)$. On the corresponding arms this quotient
deviates from $\kappa(q_{j'})$ by at most $1/2$. Thus $O$ misses
the auxiliary trees. On all remaining pieces the map
$\lambda(s,y,z)=\kappa^{-1}(y/s)$ is defined and continuous on $O$.
It is constant on every path in $O$ by total disconnectedness of $K$.

Let $r$ be the proposed left inverse. The set $r^{-1}(O)$ contains a
neighborhood of $q_j$ in $S_v$. Choose $k$ so large that every
two-arm arc of \eqref{eq:tips} at $j,k$ lies in this neighborhood,
regardless of $l$. The two values of $\lambda r$ at its tips are
equal. Letting $l\to\infty$ with $k$ fixed gives
$a_{0,k,0}=a_{0,k,1}$, a contradiction.
\end{proof}

\begin{lem}\label{lem:retract}
For a translation using only $\row E,\row R$, the canonical embedding
admits a continuous left inverse in either construction. The same
holds for the ambient canonical self-embedding of $Z$.
\end{lem}
\begin{proof}
The image of $h_K$ is closed, contains every end and contains the
entire $\row F$ test. Retract $K$ onto $h_K(K)$ by a map $\rho$ fixing
the image and sending each omitted isolated marker $a$ to an image
point at distance at most $2\delta(a,h_K(K))$. At an image point
continuity follows from the triangle inequality. All other points
are isolated.

Fix the whole image of the canonical embedding, including every
auxiliary tree when present. Send an omitted radial interval to the
radial interval with label $\rho(a)$, preserving the radius.
Collapse omitted terminal segments to the projected marker.
On each omitted signed tree collapse the stem to $o$ and send the
point \eqref{eq:arm} to $r_{\rho(a_l)}(s)$. These formulas agree
at the joints. For sequences through distinct attachments, compare
with the radial part as in Lemma~\ref{lem:extend}, now using
continuity of $\rho$. The auxiliary trees are fixed together with
all their possible limits. This gives a retraction onto the image,
and composing with the inverse on the image gives a left inverse.
\end{proof}

\subsection{The equivalences and the parameter map}

We prove cases~\ref{item:one} and~\ref{item:simple} of
Theorem~\ref{main:diagram}. For case~\ref{item:simple} omit all
auxiliary trees, keeping the same marker tests. A positive instance
of any row has a single typed witness by \eqref{eq:predicate}.
Use its translation and the canonical extension. For $\row E$
it is a homeomorphism, for $\row B$ a continuous bijection, and
for $\row I,\row T,\row F$ we get the corresponding injection or
embedding by Proposition~\ref{prop:K} and Lemmas~\ref{lem:extend}
and~\ref{lem:aux}. For $\row R$ use Lemma~\ref{lem:retract}.

Conversely, any continuous injection gives an admissible sequence
by Propositions~\ref{prop:read} and~\ref{prop:K}. An embedding
restricts to an embedding of $K$, and a closed embedding restricts
to a closed embedding since $K$ is closed in $S_u$. A continuous
bijection maps markers onto markers by Proposition~\ref{prop:read},
so all the $\N$ types vanish by considering the zero in each core
level. For a homeomorphism the two requirements together leave
only $\row E$. For a retract in the full construction
Lemma~\ref{lem:obstruction} further excludes type $\row F$.
In the simplified construction a closed embedding already gives
$x\,Q_{\row F}\,y$ and we have assumed $Q_{\row F}=Q_{\row R}$.
In each case the allowed types are precisely sufficient by
Lemma~\ref{lem:path}.

It remains to check the parametrization. For $u\in V$, let $P_u$
be the orthogonal coordinate projection zeroing the vectors
$\ee_i,\ee_{i,l}$ for $i=(\tau,n)$ with $\tau\notin\A_u$ and
fixing the other coordinates. On the two omitted trees this
collapses the stems to $o$ and sends the arms to their radial
intervals. Hence
\begin{equation}\label{eq:projection}
       S_u=P_u[Z]=Z\cap P_u[\ell^2].
\end{equation}
These are commuting $1$-Lipschitz retractions on $Z$. Each triple
has membership determined by finitely many bits of $u$, since only
the core colors vary. The displacement on a pair of trees is at most
$\sqrt2\eps_i$. Consequently $u\mapsto P_u|_Z$ is continuous in the
uniform metric. The images vary continuously in Hausdorff distance
and hence are Effros Borel by the open hit tests. Distinct parameters
give different colors at a zero core marker at a level distinguishing
their prefixes. The corresponding triples and spaces differ, so the
family is homeomorphic to $V$ in Hausdorff distance. This proves the
two cases.

\begin{proof}[Proof of Theorem~\ref{main:homeo}]
Apply case~\ref{item:simple} with all five quasi-orders full.
For the original coding it suffices to fix a closed embedding of $Z$
into $\R^\N$. For an explicit construction, take a countable dense list $(b_i)_{i\ge1}$ in $Z$ and set
$r_i(z)=d(z,b_i)$ and
\[
 t_k(r)=\sum_{i\ge1}2^{-i}\max(0,1/k-r_i),\qquad r_i\ge0,\ k\ge1.
\]
These functions are continuous by uniform convergence. Use the
interleaved coordinates $(r(z),(1/t_k(r(z)))_{k\ge1})$.
The denominators are positive. The distance coordinates already
give a topological embedding by approximating any point by a
$b_i$. At a product limit all $t_k$ are positive, hence $\inf_i r_i=0$.
Choosing a small limiting coordinate puts the tail in an arbitrarily
small ball about one $b_i$. Completeness yields a limit in $Z$.
This proves closedness. The induced map on closed subsets is Borel
by open hit tests. Apply Proposition~\ref{prop:upper}. The same
conclusion holds for closed subsets of the Urysohn universal space,
using an isometric copy of the complete metric space $Z$.
\end{proof}

\section{A contractible realization of the full diagram}\label{sec:books}

We now keep the auxiliary trees and make the spaces contractible by
collapsing one end of a product. We need to ensure that maps of the
new spaces still recognize the old ones. Ten pages meeting along an
interval will distinguish a central copy of the original space, since
every point other than the root has at most nine arc directions.
To recover surjectivity for a continuous bijection, we also mark the
ends of the transverse star.

\subsection{The construction}

Let $S$ denote $Z$ or an $S_u$ in case~\ref{item:one} of
Theorem~\ref{main:diagram}. Let $G$ be a star of ten unit intervals
with center $c$ and distinguished terminal $e$. Realize it along ten
orthogonal coordinate axes with $c=0$. Write $d_G$ for its intrinsic
path metric. In a Hilbert direct sum take
\begin{equation}\label{eq:W}
        \{(d_G(t,e)x,t): x\in S,\ t\in G\}.
\end{equation}
We use product notation away from $e$. The slice over $e$ has
collapsed to a point, and approaching $e$ forces convergence to
that point uniformly in $x$ by boundedness of $S$. Elsewhere we
can divide by $d_G(t,e)$, so the set is closed. We identify
$S$ with $S\times\{c\}$ and $G$ with $\{o\}\times G$. They meet
at the common center.

A book with $m$ pages is the product of $[0,1]$ and a star of $m$
nondegenerate closed intervals. Its spine is the interval over the
center. We also use a compact book with countably many pages by
taking the star along orthogonal axes with lengths $2^{-n}$, $n\ge1$.
At each of the ten terminals of the distinguished $G$ attach two
copies of this compact book by one endpoint of the spine, giving
each book a fresh orthogonal summand translated to its attachment
point. Write $W(S)$ for the space so obtained and $J$ for the
finite tree formed by $G$ and the twenty extra spines.

\begin{lem}\label{lem:W}
The space $W(S)$ is bounded, closed, two-dimensional and contractible.
Root-preserving continuous maps between the original spaces lift by
acting on $x$ and fixing $t$ and all extra books. This operation
preserves injections, embeddings, closed embeddings, bijections and
composition.
\end{lem}
\begin{proof}
The dimension bound follows from the countable closed sum theorem
on the regions $d_G(t,e)\ge1/n$, the collapsed point and the extra
books. Each region has dimension at most two by the product inequality.
The books contain squares. Contract the extra books to their points
of attachment and then move $t$ at constant speed along its arc to
$e$, keeping $x$ fixed. This is continuous at the collapse because
the distance to $e$ only decreases. Elsewhere use product coordinates.
For lifts, the same uniform convergence at $e$ applies both to a map
and, for embeddings, to its inverse on the image. The other assertions
follow on the product region and the finitely many extra books.
\end{proof}

\subsection{How to recognize the central slice}

Say that a point \emph{admits $m$ pages} if a book with $m$ pages
embeds with the point in the relative interior of its spine. We mean
the spine with its two endpoints removed. This property passes forward
under continuous injections by compactness of finite books.

\begin{lem}\label{lem:local}
In the product of a finite tree and an interval, a point whose tree
coordinate has $d$ directions admits at most $\max(2,d)$ pages.
\end{lem}
\begin{proof}
We can enlarge the interval at an endpoint. For $d\le2$ a neighborhood
embeds in the plane. Two pages contain an open disk about an interior
spine point, so by invariance of domain their image contains a
neighborhood of that point in the plane. A third page is impossible.

For $d\ge3$ work in a small target book with $d$ pages. Shrink the
proposed source book around the given point to lie there. If it has at
least three pages, the plane argument forces its interior spine into
the target spine. The image of a short open spine interval is open
in that line. By shrinking again, we may assume that every target
spine point in the neighborhood already has a preimage on the
source spine. Each adjacent open half-page therefore misses the spine
and lies in one target page by connectedness. Two in the same page
would embed an open disk in a closed half-plane with center on its
boundary, contrary to invariance of domain.
\end{proof}

\begin{lem}\label{lem:recognize}
The closure of the points admitting arbitrarily many finite pages
in $W(S)$ is $J$. The closure of the points admitting ten pages is
$J\cup S$.
\end{lem}
\begin{proof}
On the interiors of the arms of $G$, use arbitrarily many arcs of
$S$ meeting only at $o$ and multiply by a short interval of $G$.
The extra spines have the same property on their interiors. In the
central slice, interior points of arcs of $S$ are dense and admit
ten pages by taking the product with $G$ near $c$.

For the reverse inclusions, points of the extra books off their
spines have neighborhoods embeddable in the plane. At a point of
the main piece off $G$, a sufficiently small connected subbook of
any proposed embedding lies in
$(S\setminus\{o\})\times(G\setminus\{e\})$. Its first projection is
connected, hence contained in one of the finite trees of
Lemma~\ref{lem:aux}. Off the central slice the second factor is
locally an interval, so Lemma~\ref{lem:local} gives at most nine
pages. On the central slice the product of the two trees may have
branching in both factors. Along an embedded spine there is an
interior point avoiding the finitely many pairs of branch points.
At that point one factor is locally contained in an interval and
the other has order at most ten. Lemma~\ref{lem:local} again bounds
the number of pages, now by ten. Finally $J$ and $J\cup S$ are closed.
\end{proof}

\begin{prop}\label{prop:restrictW}
A continuous injection $h:W(S_u)\to W(S_v)$ maps the distinguished
$G$ onto $G$ and the central $S_u$ into $S_v$. If it is a bijection,
it maps $S_u$ onto $S_v$.
\end{prop}
\begin{proof}
By Lemma~\ref{lem:recognize}, $h$ takes $J$ into $J$ and $S_u$ into
$J\cup S_v$. In $J$ the center is the unique point of order ten.
The ten terminals of $G$ are precisely the points of order three.
The center is fixed and the terminals are permuted by the direction
counts and injectivity. The arcs between them give $h(G)=G$. An
arc in $S_u$ starting at the center cannot visit any other point
of $G$ under $h$. Since the extra spines attach at the terminals,
this forces $h(S_u)\subseteq S_v$.

For surjectivity, remove $G$ on the two sides. The components are
the extra books minus their attachment points and the products
\[
       A\times(G\setminus\{e\}),\qquad
       A\text{ a component of }S\setminus\{o\}.
\]
Indeed the extra books are separated after the removal, and in
the product region this follows by projection and connectedness.
Extra book components go into extra book components by their spines.
Product components go into product components by their central
slices. Distinct product components go into distinct ones, since
otherwise initial arcs on the central slice would overlap as in
Proposition~\ref{prop:read}.

Thus a bijection matches the product components onto one another.
Each has compact closure, obtained from $\ol A\times G$ by the
collapse in \eqref{eq:W}, and this closure includes all of $G$.
The map on matched closures is therefore a homeomorphism. Intrinsically
in each product component, the relative closure of the ten-page
points is exactly $A\times\{c\}$. This follows from
Lemma~\ref{lem:local} off the slice and the density of interior
points of arcs of $A$ on the slice. The slices therefore match
onto one another. Including the center proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:diagram}, case~\ref{item:two}]
Use $W(Z)$ and $W(S_u)$. Each $P_u$ extends by the identity on all
new coordinates, giving the lifted retraction. The uniform estimate
for the projections gains a factor of at most two in \eqref{eq:W},
so the parameter assertions persist. The positive witnesses lift
by Lemma~\ref{lem:W}, including the root-preserving left inverses
of Lemma~\ref{lem:retract}.

Conversely restrict to the central copies by
Proposition~\ref{prop:restrictW}. The restrictions of embeddings
and closed embeddings have the corresponding properties, since
the central copies are closed. For a continuous left inverse $r$
to $h$, project $r$ to $S_u$ where its values lie in a product
neighborhood of the central slice. On $S_v$ this gives a left
inverse to the restriction on an open neighborhood of $h(S_u)$.
Lemma~\ref{lem:obstruction} applies to just such a left inverse.
All the necessary conditions in the one-dimensional proof now apply.
\end{proof}

\section{Maps on a single space}\label{sec:applications}

\subsection{Diagonal sign changes}

Take any of the three ambient spaces in Theorem~\ref{main:diagram}.
Use $Z,S_u$ also for the two-dimensional versions.
For a potential pair $i$ of trees, change the signs on the block
consisting of $\ee_i$ and the seven $\ee_{i,l}$ in
\eqref{eq:arm}. This linear isometry exchanges the two trees pointwise
in their parameters. All other pieces are fixed. In the construction
\eqref{eq:W} it acts on the first factor and is the identity on the
extra books. Arbitrary simultaneous choices of sign changes therefore
give a subgroup $H$ of $\Isom(Z)$ isomorphic to $(\Z/2\Z)^\N$.
The action is faithful since both trees of every pair occur in $Z$.
Changing block $i$ moves points by at most $2\sqrt2\eps_i$ in
dimension one and at most twice this in dimension two. At each
point at most one block can contribute to the displacement. Thus
the parametrization is continuous even in the uniform metric, and
$H$ is compact.

Let $\iota_u$ flip exactly the blocks for triples outside $\A_u$.
The map $u\mapsto\iota_u$ is continuous and injective. There are
always absent triples, so each $\iota_u$ has order two.
The coordinate projections of \eqref{eq:projection} satisfy
\begin{equation}\label{eq:fix}
   P_u=\tfrac12(\id+\iota_u),\qquad P_u[Z]=\Fix_Z(\iota_u)=S_u .
\end{equation}

\begin{prop}\label{prop:intertwine}
For any diagram in Theorem~\ref{main:diagram} the same parameters
realize each row $a$ by the existence of a map $f:Z\to Z$ of that
row satisfying
\begin{equation}\label{eq:intertwine}
                  f\iota_{u(x)}=\iota_{u(y)} f .
\end{equation}
For $\row R$ one may also require the left inverse to intertwine in
the opposite direction.
\end{prop}
\begin{proof}
Write $u=u(x)$, $v=u(y)$. A positive witness has a canonical ambient
map by Lemmas~\ref{lem:extend}, \ref{lem:aux} and~\ref{lem:W}.
It sends the pair $(\tau,n)$ to $(h_K(\tau),n)$, preserving the
copy index $n$ and the sign, and reflects as well as preserves
membership in the ternary relation. Thus it intertwines. For a
retract witness its ambient image contains either both or neither
tree in each pair. The retraction in Lemma~\ref{lem:retract} collapses
the two members of an omitted pair by the same formula and so commutes
with $\iota_v$. Composing with the inverse on the image gives the
required left inverse.

In the other direction every intertwiner takes fixed points to
fixed points, and for an injective intertwiner $f(z)$ fixed implies
$z$ fixed. Thus bijections restrict onto, and closed embeddings
restrict to closed embeddings. If $r$ is any continuous left inverse,
then $P_u r|_{S_v}$ is a continuous left inverse to the restricted
map. Theorem~\ref{main:diagram} applies to the restrictions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:conjugacy}]
Use the contractible one-dimensional version and take the five
quasi-orders full. The homeomorphism row of
Proposition~\ref{prop:intertwine} gives the lower bound on the
Cantor set of the $\iota_u$. On all of $H$, conjugacy by
$\Homeo(Z)$ is $\Sii$ by the proof of Proposition~\ref{prop:upper}
with the additional identity \eqref{eq:intertwine}. Evaluation of
elements of $H$ is continuous.

For the assertion about one class, take a universal $\Sii$ subset
$A\subset C^2$. Its sections continuously reduce to $A$ by adjoining
a fixed coordinate. Thus $A$ is complete, since any zero-dimensional
Polish space embeds into $C$ with Borel image. On $C^2$ with an
isolated point $*$ adjoined, take the equivalence relation with
$A\cup\{*\}$ as one class and all other classes singletons.
This is $\Sii$. The parameter map is continuous, so the conjugacy
class of $\iota_{u(*)}$ has complete intersection with the Cantor
set. The same proof using $S_{u(*)}$ gives one complete homeomorphism
class on the family of retracts.
\end{proof}

\subsection{Two ways of factoring a retraction}

For continuous self-maps $P,Q$ of $Z$, continuous reducibility
in the sense of Carroy and Pequignot \cite[Definition~1.1]{CP}
asks for $P=\tau Q\sigma$ with $\sigma:Z\to Z$ continuous and
$\tau$ continuous on the actual intermediate range $Q\sigma[Z]$.
Requiring both factors to be continuous self-maps of $Z$ gives
Green's $\mathcal J$-preorder on the monoid of continuous self-maps.

\begin{cor}\label{cor:factor}
On the commuting Cantor family of $1$-Lipschitz retractions in the
one-dimensional contractible version, both factorization relations
are complete $\Sii$ quasi-orders. They and topological conjugacy
of the retractions can simultaneously represent any prescribed
$\Sii$ relations $Q_{\row R}\subseteq Q_{\row T}$ and
$Q_{\row E}\subseteq Q_{\row R}$, where the first two are
quasi-orders and the last is an equivalence relation.
\end{cor}
\begin{proof}
Let $P,Q$ be retractions with images $A,B$. A factorization gives an
embedding $Q\sigma|_A:A\to B$ whose inverse on its range is the
restriction of $\tau$. When $\tau$ is total, $P\tau|_B$ is a continuous
left inverse on $B$. Conversely, for an embedding $j:A\to B$ take
$\sigma=jP$ and $\tau=j^{-1}$ on $j[A]$. Given a continuous left
inverse $r:B\to A$, use the total $\tau=rQ$. Thus the two relations
correspond respectively to $\row T$ and $\row R$ on the images.

A conjugacy of retractions carries one image homeomorphically to
the other. Conversely the canonical ambient homeomorphism arising
from an $\row E$ witness intertwines the projections, since it
preserves the active trees and commutes with the radial collapse
on the inactive ones. Now take $Q_{\row F}=Q_{\row R}$,
$Q_{\row I}=Q_{\row T}$ and $Q_{\row B}=Q_{\row E}$ in
Theorem~\ref{main:diagram}. The upper bounds follow by the
correspondence on the images and Proposition~\ref{prop:upper}.
For arbitrary parameters in $V$, conjugacy is also directly
$\Sii$ by the additional composition identity.
\end{proof}

\clearpage
\subsection{Coding the conjugating maps}

Carroy, Pequignot and Vidny\'anszky \cite[Theorem~3.9]{CPV} prove
that for zero-dimensional Polish spaces $X,Y$ with $X$ not
$\sigma$-compact and $|Y|\ge2$, no standard Borel structure on the
space of all continuous maps $X\to Y$ makes evaluation Borel.
Here a related obstruction occurs for the homeomorphisms of a
connected space.

There is no standard Borel parametrization exhausting $\Homeo(Z)$
by homeomorphisms with jointly Borel evaluation. Indeed, with such a
parametrization, the identity in \eqref{eq:intertwine} for a proposed
homeomorphism could be checked on a countable dense set by Borel
tests. Conjugacy on $H$ would be analytic, contrary to
Theorem~\ref{main:conjugacy}. In particular no Polish group topology
on $\Homeo(Z)$ makes the action on $Z$ continuous.

The proof of Theorem~\ref{main:conjugacy} uses a projection
over possible conjugating maps. One can also see the complexity of
the universal quantifier in isolation. We fix a single dense set and
allow only permutations of that set as candidate restrictions. The
permutations in the lower bound below come from a single loop, so
their prefix norms are identically one. The entire obstruction is
concentrated in the certificate test.

\begin{prop}\label{prop:dense}
For the one-dimensional contractible $Z$ there is a countable dense
set $D$ such that the subgroup of permutations of $D$ extending to
homeomorphisms of $Z$ is a complete $\PiI$ set in the permutation
group of $D$ with the pointwise topology on discrete $D$.
\end{prop}
\begin{proof}
Include in $D$ the root, rational parameters on the radial intervals
of markers and rational fractions on all terminal segments, stems
and arms. Density follows from density of the markers in $K$.
A permutation extends precisely when it preserves Cauchy sequences
in both directions, a coanalytic test. Indeed, take limits along $D$.
Interleaving two approximating sequences proves independence of
choices, and the same construction for the inverse gives an inverse.
For continuity at a limit $x_n\to x$, approximate each $x_n$ and its
assigned image simultaneously within $1/n$ by a point of $D$ and its
image. The defining limit at $x$ gives convergence of the assigned
images.

Take a complete coanalytic $A\subseteq C$ and a parameter $p$ for
which $(p,x,y,w)\in U_{\row E}$ exactly when $w\in A$. Fix $u=(p,x)$.
Here we use the universal construction at an arbitrary parameter
and need no diagram laws.
For every $w$ take the unit translations along the prefixes of the
type $\row E$ loop $(u,u,w)$. Their boundary is zero. Whether or not
the letter is accepted, they permute every marker fiber since the
type uses $\Z$. On the ambient space all potential trees occur, so
the formulas for segment parameters define a permutation of $D$.
It depends continuously on $w$, since each named segment involves
finitely many markers at fixed levels. If $w\in A$ the translations
are admissible and extend to a homeomorphism. Otherwise a branch in
$D_{\row E}$ gives zero markers converging to an end whose images
are pairwise separated. This gives the continuous reduction.
\end{proof}

\end{document}